\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\hypersetup{
  pdftitle={Sharp frequency-averaged Mott order in the localized Anderson model},
  pdfauthor={Sayed Barez},
  pdfsubject={Low-frequency conductivity in the Anderson model}
}
\title{Sharp frequency-averaged Mott order\\ in the localized Anderson model}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We obtain two-sided bounds for the low-frequency averaged in-phase
conductivity of the Anderson model on \(\Z^d\), \(d\ge1\), under
full-spectrum exponential localization. For independent site potentials
with bounded density, a finite positive absolute moment, and density
bounded below on compact energy intervals, the positive-frequency
conductivity measure \(\Sigma_F\) at chemical potential \(F\) satisfies
\(\Sigma_F((0,h])\asymp h^3(\log(1/h))^{d+1}\).
The lower bound already holds on \([2h/5,3h/5]\), and the measure
dominates a constant multiple of
\(\nu^2(\log(1/\nu))^{d+1}\,d\nu\) near zero. The bounds hold at zero
and positive temperature. They apply at sufficiently large disorder in
every dimension and to Gaussian-smoothed bounded site laws at every
positive Gaussian strength in dimension two. The proof controls a
weighted Green-function shell of radius \(\log(1/h)\) and bounded
width, then uses a two-site Schur estimate for the upper bound and a
two-energy resonance for the lower bound.
\end{abstract}

\section{Introduction and statement}

Mott's formula predicts a factor \(\nu^2(\log(1/\nu))^{d+1}\) in the
in-phase conductivity at low frequency \(\nu\) in the localized
Anderson model. Klein, Lenoble and M\"uller rigorously bounded a
frequency average with logarithmic exponent \(d+2\)
\cite[Theorem 2.3]{klm}. They identify in \cite[Remark 2.5]{klm}
the geometric question underlying the extra logarithm. Resonant states
are expected to be separated by a distance of order \(\log(1/\nu)\).
Counting a ball at this scale costs one power of \(\log(1/\nu)\)
more than counting a shell of bounded width. We prove the shell bound
at deterministic energy for the logarithm of a Green-function entry,
including weights needed for the conductivity calculation.

\subsection*{The model and the conductivity measure}

Let \(H=A+V\) on \(\ell^2(\Z^d)\), where \(A\) is nearest-neighbor
adjacency and \((V_x)\) are independent copies of a real random variable
with bounded density \(\rho\) and \(\E\abs{V_0}^p<\infty\) for some
\(p>0\). We use the supremum norm \(\abs{x}\) on the lattice.
The self-adjoint domain is that of \(V\). Suppose that \(H\) has
almost surely simple pure point spectrum with a complete real
orthonormal eigenbasis \((\psi_a)\), with energies \(e_a\), and that
there are \(c,C>0\) such that
\begin{equation}\label{eq:loc}
  \E\sum_a \abs{\psi_a(x)\psi_a(y)}
              \le C e^{-c\abs{x-y}} \qquad (x,y\in\Z^d).
\end{equation}
Let \(X\) be multiplication by \(x_1\), and set \(v=i[H,X]\).
On positive frequencies the zero-temperature conductivity measure,
in the normalization of \cite[Proposition 3.10]{klm}, is
\begin{equation}\label{eq:sigma}
 \Sigma_F(B)=\pi\,\E\sum_{a,b}\abs{\psi_a(0)}^2
  \mathbf 1_{\{e_b-e_a\in B,\ e_a\le F< e_b\}}\,
  (e_b-e_a)\abs{\ip{\psi_b}{X\psi_a}}^2,
 \qquad B\subset(0,\infty).
\end{equation}
We justify the eigenbasis form of the velocity correlation measure in
Section~\ref{sec:prelim}. We write \(\Sigma_F^\tau\) for the measure at
temperature \(\tau>0\). It is the mixture of \(\Sigma_U\) over \(U\)
with density \(-f'_{F,\tau}(U)\), where
\(f_{F,\tau}(U)=(1+e^{(U-F)/\tau})^{-1}\)
\cite[Remark 3 and eq.~(2.49)]{kmtemp}. This follows by writing
\(f_{F,\tau}(E_1)-f_{F,\tau}(E_2)\) as the integral of
\(-f'_{F,\tau}(U)\) over \(E_1\le U<E_2\) in the
positive-frequency formula. Set \(\Sigma_F^0=\Sigma_F\).

\begin{theorem}\label{thm:mott}
Assume \eqref{eq:loc}. For \(F\) in a compact interval and
\(0\le\tau\le\tau_0<\infty\), one has, uniformly for sufficiently small \(h>0\),
\begin{equation}\label{eq:bound}
 \Sigma_F^\tau((0,h])
        \le C h^3(\log(1/h))^{d+1}.
\end{equation}
If \(\operatorname*{ess\,inf}_{I}\rho>0\) on every compact interval
\(I\) of positive length, then also
\begin{equation}\label{eq:lower}
  \Sigma_F^\tau([2h/5,3h/5])
        \ge c h^3(\log(1/h))^{d+1}.
\end{equation}
Under the latter hypothesis the measure dominates
\(c\nu^2(\log(1/\nu))^{d+1}\,d\nu\) on a sufficiently small positive
interval. The conclusions apply in each coordinate direction.
\end{theorem}

In particular the average \(\Sigma_F^\tau((0,h])/h\) has order
\(h^2(\log(1/h))^{d+1}\) under the two-sided density assumptions.
The bounds concern the integrated measure and determine its scale
up to constants.

\begin{corollary}\label{cor:applications}
For the scaled site law of \(\lambda V_0\), \eqref{eq:loc} holds
when \(\lambda\) is sufficiently large. Thus Theorem~\ref{thm:mott}
applies at strong disorder in every dimension. In dimension two it
also applies to the law of \(Y+\sigma Z\) for any \(\sigma>0\), with
\(Y\) bounded and \(Z\) an independent standard Gaussian, by
\cite[Theorem 1]{gauss}.
\end{corollary}

For the first conclusion we include the large-disorder argument in
Section~\ref{sec:strong}, following the fractional-moment method of
\cite{am}. For the second, the stated localization theorem gives the
simple pure point spectrum and full-spectrum decay of the expected
total variation of mixed spectral measures, which equals the left
side of \eqref{eq:loc} in the simple pure point case. Gaussian
convolution with a compactly supported law gives a bounded density
with positive infimum on each compact interval and finite moments.

\section{Spectral preliminaries}\label{sec:prelim}

For covariant bounded operators define the trace per unit volume
\(\mathcal T(B)=\E\ip{\delta_0}{B\delta_0}\). Stationarity and
Cauchy--Schwarz imply \(\mathcal T(BC)=\mathcal T(CB)\) by summing
matrix entries over the intermediate site. In the pure point setting
there is also the identity
\begin{equation}\label{eq:trace}
 \mathcal T(B)=\E\sum_a\abs{\psi_a(0)}^2\ip{\psi_a}{B\psi_a}.
\end{equation}
To see this, expand the inner product at a site \(x\), translate
\(x\) to zero, and then sum \(\abs{\psi_a(-x)}^2\) over \(x\).
The expansion is absolutely integrable by Cauchy--Schwarz and
\(\sum_a\abs{\psi_a(0)}^2=1\).

Almost surely every eigenvector has exponential decay by
\eqref{eq:loc}. Indeed, almost surely for every \(x\) the sum over
\(y\) of the correlator with a small positive exponential weight
is finite, and for each eigenvector one can choose \(x\) with a
nonzero coefficient. Consequently \(v_{ba}=
i(e_b-e_a)\ip{\psi_b}{X\psi_a}\). With \(P_I=\mathbf 1_I(H)\)
the velocity correlation measure is the finite positive measure
\begin{align}
 M(I_1\times I_2)
 &=\E\sum_{a,b}\abs{\psi_a(0)}^2
       \mathbf 1_{I_1}(e_a)\mathbf 1_{I_2}(e_b)
       \abs{\ip{\psi_b}{v\psi_a}}^2 \notag\\
 &=\E\sum_y\abs{(P_{I_2}vP_{I_1})(0,y)}^2 .                     \label{eq:measure}
\end{align}
This follows from \eqref{eq:trace} and traciality, applied to the two
orders of the product and its adjoint. The eigenvector formula is
measurable, for example by enumerating the atoms of a positive weighted
sum of the coordinate spectral measures and projecting coordinate
vectors onto their one-dimensional eigenspaces. It is independent of
signs and of the enumeration.
The expected squared norm of \(XP_{(-\infty,F]}\delta_0\) is
finite by \eqref{eq:loc}, since the projection entries are bounded
by the eigenfunction correlator and have modulus at most one.
Combining the velocity identity with \cite[eq.~(3.51)]{klm}
gives \eqref{eq:sigma}, equivalently
\begin{equation}\label{eq:kubo}
 \Sigma_F(B)=\pi\int_{\R^2}
   \mathbf 1_{\{h\in B,\ E_1\le F<E_2\}}\,h^{-1}\,dM(E_1,E_2),
 \qquad h=E_2-E_1,\quad B\subset(0,\infty).
\end{equation}
In particular there is no need for a density of \(M\) to define the
measure. Finiteness follows also from Cauchy--Schwarz in
\eqref{eq:sigma}, using the bounded velocity and the variance of \(X\)
on each eigenvector. By stationarity the mean variance, weighted
by \(\abs{\psi_a(0)}^2\) and summed over \(a\), is
\(\frac12\E\sum_{a,y}y_1^2\abs{\psi_a(0)\psi_a(y)}^2\), finite
by \eqref{eq:loc}.

\begin{lemma}\label{lem:columns}
For deterministic \(E\in\R\), the operator \(H-E\) has trivial kernel
almost surely and its inverse \(G_E=(H-E)^{-1}\), taken on its spectral
domain, has coordinate columns through power three. There are
\(\gamma,c,C>0\) independent of \(E\) and \(x\) such that
\begin{equation}\label{eq:columns}
 \PP\!\left(\norm{ e^{\gamma\abs{\cdot-x}}G_E^k\delta_x}_2>t\right)
       \le Ct^{-c},\qquad 1\le k\le3,\quad t\ge1 .
\end{equation}
\end{lemma}

\begin{proof}
Scalar spectral averaging gives
\(\E \ip{\delta_x}{P_I\delta_x}\le\norm{\rho}_{\infty}|I|\).
Indeed, condition off \(x\); the diagonal resolvent at a nonreal
spectral parameter is a scalar reciprocal as a function of \(V_x\).
The integrated imaginary part of this reciprocal is at most
\(\pi\norm{\rho}_{\infty}\). Stieltjes inversion gives the assertion.
In particular there is almost surely no eigenvector at any given
deterministic energy. This argument also works on every deterministic
lattice subgraph.

For \(I_j=[E-2^{-j},E+2^{-j}]\), the probability that the trace
of \(P_{I_j}\) in the ball of radius \(Aj\) around \(x\) exceeds
\(1/2\) is \(O_A((1+j)^d2^{-j})\).
On its complement each normalized eigenvector of energy in \(I_j\)
has at least half its squared mass outside the ball. Therefore
\[
 \ip{\delta_x}{P_{I_j}\delta_x}
   \le 2\sum_{\abs{z-x}>Aj}\sum_a
                       \abs{\psi_a(x)\psi_a(z)}^2 .
\]
Use \eqref{eq:loc}, choose \(A\) large and apply Markov's inequality
with threshold \(2^{-20j}\). Except on an event of probability
\(O((1+J)^d2^{-J})\), this threshold holds for every \(j\ge J\).
Dyadic integration of the coordinate spectral measure gives
\(\norm{G_E^k\delta_x}_2\le C2^{kJ}\) for \(k\le6\).
For \(k\le3\), Cauchy--Schwarz in the eigenbasis gives
\[
  \abs{(G_E^k)(z,x)}^2
      \le \left(\sum_a\abs{\psi_a(x)\psi_a(z)}\right)
                        \norm{G_E^{2k}\delta_x}_2 .
\]
Sum with a small exponential weight in \(\abs{z-x}\), then apply
\eqref{eq:loc} and Markov's inequality to this weighted sum. Combined
with the unweighted power bound this proves \eqref{eq:columns}.
\end{proof}

\section{Thin shells for real Green functions}\label{sec:shell}

In this section work at a deterministic energy \(E\). Write \(G=G_E\),
\(g_{xy}=G(x,y)\), \(J=2+\abs E\), and
\[
 D(x,x)=0,\qquad D(x,y)=-\log\abs{g_{xy}}\quad(x\ne y),\qquad
 D_y=D(0,y).
\]
The choice \(D(x,x)=0\) is only a convention for the shell count.
The off-diagonal entries are nonzero almost surely, as shown below.
We will prove the bound
\begin{equation}\label{eq:shellmain}
 S_T(w):=\sum_y\PP(\abs{D_y-T}\le w)
          \le C J^C w(T+w)^{d-1}\qquad(T,w\ge1).
\end{equation}
Here and below \(C J^C\) denotes a fixed polynomial bound in \(J\).
We first use \eqref{eq:columns} only for \(k=1\). Constants below
depend on the site law, the dimension and the constants in that bound.

\subsection{Local estimates}

Scalar spectral averaging excludes the energy \(E\) as an eigenvalue
of every deterministic finite deletion, simultaneously by countability.
If \(U\) includes the deleted coordinates, \(D_0=U^*GU\) is invertible.
A nonzero vector \(b\) in its kernel would give an exterior
eigenvector \(GUb\) by the equation \((H-E)GUb=Ub\).
The deleted inverse, evaluated on finite exterior inputs, is therefore
the exterior restriction of \(G-GUD_0^{-1}U^*G\).
The same identity holds for exterior inputs in \(\operatorname{Dom}(G)\).
This yields the real Schur identities by solving the rows, including
the identities for further deletions.

Real inverse entries on these deterministic subgraphs have polynomial
upper tails, uniformly in the deletion and \(E\). For a single
diagonal this follows from a scalar Schur complement. For a pair,
condition outside the pair and write its compressed real inverse as the
inverse of a fixed symmetric \(2\times2\) matrix plus the diagonal
\((V_1,V_2)\). On \(\abs{V_i}\le t^{1/4}\), put \(s=V_1\) and
\(b=V_2-V_1\). For each \(b\) the exceptional set of \(s\) on which
the inverse norm exceeds \(t\) has length at most \(4/t\), since \(s\)
adds a scalar matrix. Bounded density gives probability \(O(t^{-3/4})\)
on this box. The moment assumption bounds its complement by a
negative power of \(t\).

To see that \(g_{xy}\ne0\) almost surely for \(x\ne y\), take a
shortest nearest-neighbor path and delete the path vertices and
all their neighbors at once. In the finite Schur cofactor for
\(g_{xy}\) the coefficient of the product of the off-path potentials
is the cofactor on the path, namely \(\pm1\).
No path vertex has an exterior neighbor and a shortest path has no
chord. This cofactor is thus a nonzero multiaffine polynomial in
independent continuous variables. If \(x,y\) are adjacent, the
Schur matrix has bounded size and its determinant has a polynomial
upper tail after scaling by a fixed power of \(J\).
A multiaffine polynomial in a fixed number \(n\) of independent
bounded-density variables, with full product coefficient of modulus
one, has probability \(O_n(\epsilon^{1/n})\) of modulus less than
\(\epsilon\le1\). This follows by induction, splitting according to
whether the coefficient of the last variable has modulus below
\(\epsilon^{(n-1)/n}\) and using scalar density on the complement.
For the path cofactor this is applied to the off-path variables
after conditioning on the path variables. We obtain
\begin{equation}\label{eq:adjacent}
 \PP(D(x,y)>C\log J+t)\le Ce^{-ct}\quad(x\sim y,\ t\ge0).
\end{equation}
The scalar Schur formula also gives a polynomial upper tail for
\(\abs{g_{xx}}^{-1}/J\). The same arguments apply in finite boxes
containing the relevant vertices.

For distinct \(x,y,z\), condition off \(z\) and write the scalar
Schur identities \(g_{xy}=b+pq/u\), \(g_{xz}=p/u\),
\(g_{zy}=q/u\), where \(u=V_z-a\); \(pq\ne0\) almost surely
by the off-diagonal nonvanishing on the full graph. The absolute
ratio \(\abs{g_{xy}/(g_{xz}g_{zy})}\) is \(\abs{u(1+bu/(pq))}\).
If this expression has a second root \(v_0\), it equals
\(\abs u\abs{u-v_0}/\abs{v_0}\), which is at least half the smaller
of \(\abs u,\abs{u-v_0}\). If \(b=0\) it equals \(\abs u\).
Bounded density thus yields
\begin{equation}\label{eq:triangle}
 \PP(D(x,y)>D(x,z)+D(z,y)+t\mid V_{z^c})\le Ce^{-ct}.
\end{equation}
When \(z\) is an endpoint the forward inequality holds with no error.
When \(x=y\), any needed bound on the defect \(-2D(x,z)\)
follows from the column tail in \eqref{eq:columns}.

For \(\chi\) the indicator of a finite set containing \(x\) and
excluding \(y\), the entrywise identity
\(G[H,\chi]G=[\chi,G]\) follows from the two column equations and
the finite support of \(\chi\). In particular,
\begin{equation}\label{eq:cut}
 \abs{g_{xy}}\le\sum_{(u,v)}\abs{g_{xu}}\abs{g_{vy}},
\end{equation}
summing over both orientations of the edges crossing the cut.
If a cut and its endpoints belong to a box of radius polynomial
in \(R\ge J\), then outside an event of probability \(O_N(R^{-N})\)
all the forward triangle defects for triples in that box are
\(O_N(\log R)\), every adjacent \(D\) is \(O_N(\log R)\) from above,
and each \(\abs{g_{xx}}\) is at most \(R^{C_N}\).
This is a union bound from \eqref{eq:columns},
\eqref{eq:adjacent} and \eqref{eq:triangle}.
In particular, for the cut \(\abs{u-x}<r\) with
\(2\le r<\abs{x-y}\), there is a point \(u'\) at distance \(r\)
from \(x\) with
\begin{equation}\label{eq:reverse}
 D(x,u')+D(u',y)\le D(x,y)+C_N\log R.
\end{equation}
Take a maximizing term in \eqref{eq:cut}, and move whichever
endpoint is inside the cut to the outside endpoint by
\eqref{eq:triangle}. Factors associated with a diagonal or with
the number of edges cost at most \(O_N(\log R)\).

Chaining \eqref{eq:adjacent} and \eqref{eq:triangle} along a
shortest path and bounding the negative part by
\eqref{eq:columns} gives
\begin{equation}\label{eq:moments}
 \norm{D(x,y)}_{L^p}\le C_p\abs{x-y}\log J,\qquad
 D(x,y)\ge\gamma\abs{x-y}-Z_x,\qquad
 \PP(Z_x>t)\le Ce^{-ct}.
\end{equation}
Here \(Z_x\) is the positive logarithm of the weighted norm in
\eqref{eq:columns}. The upper bound before taking moments is
\(\PP(D(x,y)>C\abs{x-y}(\log J+t))\le C\abs{x-y}e^{-ct}\),
by a union bound for the individual steps. The moment bound in
\eqref{eq:moments} uses the triangle inequality for \(L^p\) on the
sum of the step costs and positive defects.

\subsection{A deterministic norm and its error}

We claim that a norm \(\mu\) on \(\R^d\) satisfies
\begin{equation}\label{eq:homog}
 \begin{gathered}
      c\abs v\le\mu(v)\le C\log J\abs v,\\
 \PP\!\left(\max_{\abs x,\abs y\le R}
  \abs{D(x,y)-\mu(y-x)}>R^{0.95}\right)\le C_N R^{-N}
       \qquad (R\ge C_N J^{C_N}).
 \end{gathered}
\end{equation}
The tolerance in the second line can be multiplied by any fixed
positive constant by increasing the required scale.
Let \(m(x)=\E D(0,x)\). By stationarity and \eqref{eq:triangle},
\(m(x+y)\le m(x)+m(y)+C\) whenever \(0,x,x+y\) are distinct.
By \eqref{eq:moments} we may add a constant \(A_0\) and put
\(f(x)=m(x)+A_0\) for \(x\ne0\), \(f(0)=0\), to obtain a
symmetric subadditive function with
\(c\abs{x}\le f(x)\le C\log J\abs{x}\).
On lattice vectors set \(\mu(x)=\lim_{n\to\infty}f(nx)/n\) by
subadditivity. Its subadditivity, rational homogeneity and the two
bounds extend it to a norm on \(\R^d\), with \(\mu\le f\) on lattice
vectors.

We first estimate fluctuations about \(m\). Take
\(r=\lfloor R^{1/3}\rfloor\), where \(R\ge J\) is large.
With probability \(1-O_M(R^{-M})\), the local estimates from
\eqref{eq:adjacent}--\eqref{eq:moments} hold simultaneously in
\(\abs x\le R^3\) with logarithmic error \(C_M\log R\), and
\begin{equation}\label{eq:linearD}
 \gamma\abs{x-y}-C_M\log R\le D(x,y)
                  \le C_M\abs{x-y}\log R .
\end{equation}
The last upper bound follows by concatenating nearest-neighbor steps.
Fix \(x,y\) in the central box with \(\abs{x-y}\le R\).
Use paths with \(O_M(R\log R/r)+2\) steps of length \(r\), allowing
a shorter last step. Path vertices lie in the larger box. For a step
\((a,b)\) use the logarithmic cost from its Dirichlet Green entry
in the box of radius \(\ell=\lceil C'_M r\log R\rceil\) about \(a\),
clipped to \([0,C''_M r\log R]\). A zero entry or a singular
finite matrix is assigned the upper clip. On an event of probability
\(1-O_M(R^{-M})\), every such cost differs from \(D(a,b)\) by
at most \(C_M\log R\). To check this, restrict the full inverse
column at \(a\) to the box. The boundary error decays exponentially
in \(\ell\), times the full weighted column norm. The finite inverse
norm, by spectral averaging and a trace bound, and the full weighted
norm are polynomial in \(R\) simultaneously outside arbitrarily
small inverse-power probabilities. By choosing \(C'_M\) large,
the entrywise error is smaller than half the full entry in absolute
value by \eqref{eq:linearD}. Clipping at zero costs \(O_M(\log R)\);
the upper clip may be taken inactive on this event.

Partition the lattice into blocks of side \(\ell\) and require
the paths to have at most \(C'''_M(\log R)^2\) departures in each
block. These are deterministic constraints. On the good event
there exists a path satisfying them obtained by iterating
\eqref{eq:reverse} toward \(y\) until the final short step.
Each step reduces the remaining \(D\)-value by at least
\(\gamma r/2\) for large \(R\), using \eqref{eq:linearD}. This
bounds both the number of steps and their spatial extent.
For any two departure sites \(a,b\) in one block the remaining
values \(D(a,y),D(b,y)\) differ by at most \(C_M\ell\log R\),
using the forward triangle bounds in both directions. Hence
the block departure count is at most \(C'''_M(\log R)^2\).
The deterministic class is nonempty since the construction works
on an event of positive probability. The zero-step case is allowed
for coincident endpoints.
Let \(F_*\) be the minimum cost. The forward triangle bound gives
\[
 F_*\ge D(x,y)-C_M R(\log R)^2/r
\]
on the good event. The constructed path gives the reverse inequality
with the same error by \eqref{eq:reverse}. The mean comparison follows
with error \(O_M(R(\log R)^2/r+1)\) by Cauchy--Schwarz on the
exceptional event, using \eqref{eq:moments} and the deterministic
polynomial bound on \(F_*\).

To concentrate \(F_*\), independently redraw one block of potentials.
For an original minimizing path, the increase after a redraw is at most
the sum of maximal costs of its steps whose boxes touch that block.
Denote these bounds by \(b_i\) for a fixed ordering of minimizing
paths. Deterministically
\[
 b:=\max_i b_i\le C_M r(\log R)^3,\qquad
 \sum_i b_i^2\le C_M Rr(\log R)^5=:v_*,
\]
since each step touches a bounded number of blocks, and only departures
in a bounded number of neighboring blocks can contribute to \(b_i\).
Increase \(v_*\) if necessary so \(v_*\ge b^2\).
If \(Z=F_*-\E F_*\), variance tensorization under independent
redraws gives, for integers \(q\ge1\),
\[
 \operatorname{Var}(\abs Z^q)
   \le C q^2 v_*\,\E(\abs Z+b)^{2q-2}.
\]
By exchangeability it suffices to consider changes that increase
\(F_*\); apply the mean-value bound to each such change with its
bound \(b_i\). For \(q=1\) this gives the starting second moment
(one may apply tensorization to \(F_*\) itself).
For \(q\ge2\), bound \((\E\abs Z^q)^2\) by
\((\E\abs Z^{2q-2})^{q/(q-1)}\) and induct to get
\(\E\abs Z^{2q}\le C_q v_*^q\).
Thus \(D(x,y)\) is within \(R^{0.8}\) of \(m(y-x)\) outside
an event of probability \(O_N(R^{-N})\), using \(r=\lfloor R^{1/3}\rfloor\)
and sufficiently many moments. In this argument \(M\) in the Green
function estimates is chosen large relative to the required \(N\).
Fixed multiples of the box size and polynomially many pairs are
handled by increasing the constants and the probability exponent.

It remains to estimate \(f-\mu\). For an integer \(s\ge J\) let
\(\mu_s\) be the gauge of the convex hull of \(u/f(u)\) over
lattice points with \(\abs u=s\).
The coordinate steps show \(\mu_s\le C\log J\abs{\cdot}\) and
\(\mu\le\mu_s\). Express a given lattice vector as a positive real
combination of at most \(d+1\) such steps at total \(f\)-cost
\(\mu_s\) of the vector. Round the coefficients down and use
subadditivity and the bound on \(f\) for the lattice remainder.
This gives
\begin{equation}\label{eq:fmus}
 f(x)\le \mu_s(x)+Cs\log J.
\end{equation}
For \(\abs x=s^2\), take a sample where \(D(0,x)\le f(x)+s^{1.6}\),
where all costs of steps of length \(s\) in \(\abs y\le s^6\)
are within \(O(s^{0.8})\) of their means, and where the logarithmic
cut and triangle bounds hold in this box. Such a sample exists by
the concentration estimate at scales \(s\) and \(s^2\), using
stationarity and an inverse-power error with exponent large enough
for the union over the smaller steps. Iterate \eqref{eq:reverse}
with these steps. There are \(O(f(x)/s)\) steps and the path stays
in the prescribed box. The sum of their \(D\)-costs is bounded
by \(D(0,x)+O(f(x)\log s/s+\log s)\). Since
\(\mu_s(u)\le f(u)\) for these steps, their errors cost
\(O(f(x)s^{-0.2})\); the last short step costs at most \(Cs\log J\).
Using \(f(x)\ge c s^2\) and \(s\ge J\) proves
\(\mu_s(x)\le (1+Cs^{-0.2}) f(x)\).
Apply this to the generating lattice points of
\(\mu_{s^2}\) to get \(\mu_s\le(1+Cs^{-0.2})\mu_{s^2}\).

Along \(s,s^2,s^4,\ldots\) the norms tend pointwise to \(\mu\).
Indeed, for any fixed lattice direction \(x\ne0\), choose lattice
points \(u_n\) with \(\abs{u_n}=n\) within bounded distance of
\(nx/\abs x\). Their normalized \(f\)-costs tend to
\(\mu(x)/\abs x\) by comparison via subadditivity with integer
multiples of \(x\). Use \(\mu_n(u_n)\le f(u_n)\), the uniform
Lipschitz bound on \(\mu_n\), and \(\mu\le\mu_n\).
Continuity extends convergence from rational directions.
Taking the product of the comparison factors gives
\(\mu_s\le(1+C's^{-0.2})\mu\). Now \eqref{eq:fmus} with
\(s=\lfloor R^{1/2}\rfloor\) gives a bias of
\(O(R^{0.9}\log J)\) on \(\abs x\le2R\).
For \(R\ge C_N J^{C_N}\) this bias and the fluctuations are
less than any fixed multiple of \(R^{0.95}\).
This proves \eqref{eq:homog}.

\subsection{Charging unsuccessful local estimates}

For fixed \(T\ge1\) put
\[
 H_T^*=\sup_{w\ge w_0}\frac{S_T(w)}{w(T+w)^{d-1}},
\]
where \(w_0\ge1\) will be fixed below. It is finite for each \(T\):
\eqref{eq:moments} bounds \(S_T(w)\) by \(C(T+w)^d\).
Suppose \(B_y\) has conditional probability at most \(q\) given
all potentials outside a predetermined set of at most \(m\ge1\)
sites, which may depend on \(y\). A local event on those sites
of unconditional probability at most \(q\) is an example. Then
for \(w\ge w_0\),
\begin{equation}\label{eq:charge}
 \sum_y\PP(B_y,\abs{D_y-T}\le w)
    \le C H_T^* \sqrt q\,(w+m^2)(T+w+m^2)^{d-1}.
\end{equation}
For the proof, a single-site redraw changes \(D_y\) by a variable
with a uniformly exponential tail when the other sites are fixed,
outside a null set. The entry \(g_{0y}\) is a ratio of affine
functions of the one variable by the rank-one resolvent identity.
Constant factors cancel in the logarithmic difference. For a
real root \(a\) the logarithm of \(\abs{V-a}/(1+\abs a)\) has
uniform exponential tails in both directions. For the lower
tail at threshold \(\epsilon\), use bounded density if
\(\abs a\le\epsilon^{-1/2}\), and the absolute moment bound
otherwise. The upper tail follows from
\(\abs{V-a}/(1+\abs a)\le 1+\abs V\). Successive redraws of
at most \(m\) variables therefore give \(C m e^{-ct/m}\) for
the tail at \(t\) of two independent conditional copies of \(D_y\).
Comparing to an opposite side of a conditional median \(M_y\)
gives a deviation bound \(C e^{-c't/m^2}\), increasing \(C\)
at \(t\le C' m^2\).

Let \(b=C''m^2\) so the probability conditional on the outside
of \(\abs{D_y-M_y}\le b\) is at least \(1/2\).
On the event \(j=\lfloor(\abs{M_y-T}-w)_+/b\rfloor\) for the
outside configuration, the conditional probability of the joint
event is at most \(\min(q,C e^{-cj})\le C\sqrt q e^{-cj/2}\).
On the same configurations the conditional probability of
\(\abs{D_y-T}\le w+(j+2)b\) is at least \(1/2\).
Compare with twice that probability and sum over \(j\) and
\(y\). The definition of \(H_T^*\) gives \eqref{eq:charge}.

For \(R\) sufficiently large relative to \(J\), use the following
tests at \(y\), in the box of radius \(K_0R\) about \(y\)
for a sufficiently large fixed \(K_0\), with \(\delta=R^{0.95}\).
\begin{enumerate}
 \item For every pair \(a,b\) in the box the error in
       \(D(a,b)=\mu(a-b)+O(\delta)\) is at most \(\delta\).
 \item In that box \(\log^+\abs{g_{aa}}\le\delta\).
 \item For every pair there \(D_a\le D_b+D(b,a)+\delta\).
\end{enumerate}
Denote failure by \(B_y(R)\). For any fixed \(K_1\ge1\)
and any prescribed \(N\),
\begin{equation}\label{eq:badtests}
 \sum_y\PP(B_y(R),\abs{D_y-T}\le K_1R)
             \le C_N H_T^* R^{-N} T^{d-1}.
\end{equation}
We use this when \(R\ge w_0\) and \(R\ge C_N J^{C_N}\).
For the third test, \eqref{eq:triangle} and \eqref{eq:charge}
with \(m=1\) apply for triples \(0,b,a\) that are distinct.
The other cases are immediate or, when \(a=0\), follow from
the first test with tolerance \(\delta/3\) at \(b,0\).

For the first two tests, use finite boxes centered at \(y\) of
radii \(n_j=2^j\lceil R^2\rceil\), \(j\ge0\).
The column restriction argument used for the clipped costs gives
absolute entry errors \(O(e^{-c n_j})\) outside events of probability
\(O(e^{-c'n_j})\), by imposing exponential thresholds for the
inverse norm and the full column norm. For a pair in the test box,
\eqref{eq:moments} and its upper tail estimate show that a full
off-diagonal entry below \(e^{-c n_j/2}\) has probability at most
\(C R e^{-c'n_j/R}\), after reducing \(c'\) and taking \(R\) above
a fixed power of \(J\). Thus the logarithmic errors, for all such
pairs, are \(O(e^{-c''n_j})\) with failure probability
\(O_M(n_j^{-M})\) for any \(M\). The diagonal test uses the Lipschitz
function \(x\mapsto\log^+x\) on nonnegative \(x\).
Mark any first-box failure at tolerance \(\delta/6\), and each
later comparison of consecutive boxes whose error exceeds \(2^{-j}\).
Each mark has probability \(O_M(n_j^{-M})\) by \eqref{eq:homog}
at the initial scale and the finite-box estimates thereafter.
Outside the marks, telescoping and almost sure convergence imply
the desired tests at tolerance \(\delta/3\), for \(R\) large.
Every mark is local to \(O(n_j^d)\) sites. Apply \eqref{eq:charge}
with those sites and sum over \(j\), choosing \(M\) large relative
to \(N,d\); this proves \eqref{eq:badtests}. All probability
bounds just used can also be summed over polynomially many pairs,
as their inverse-power exponents were arbitrary.

\subsection{Parallel volumes and the bounded-width shell}

For a nonempty finite set \(S\subset\R^d\) write
\(V_S(r)=\vol\{z:\dist_\mu(z,S)\le r\}\).
Assign each point to a nearest seed, breaking ties by a fixed order.
Each resulting region is star-shaped about its seed. This follows
from the triangle inequality along a segment toward the seed, also
preserving every strict comparison with a higher-priority seed.
In polar coordinates about each seed in the assigned region, the
radial density divided by \(r^{d-1}\) is nonincreasing, because
each ray contributes an initial interval. Integrating the rays
and summing over seeds gives, for \(0<l<L<B\),
\begin{equation}\label{eq:volume}
 V_S(B)-V_S(B-l)\le
     \frac lL\left(\frac B{B-L}\right)^{d-1}
                   \bigl(V_S(B)-V_S(B-L)\bigr).
\end{equation}
Here \(r\) is \(\mu\)-distance along each ray, a constant multiple
of Euclidean radius on that ray. The inequality compares two
intervals with the same right endpoint.

Fix \(T\) large and put \(R=w^{1.02}\), \(\delta=R^{0.95}\),
\(e=10\delta\), where \(w_0\le w<T^{0.96}\).
Let \(\abs{t-T}\le2w\) and define the random seed set
\[
                    S=\{z\in\Z^d:D_z\le t-R\}.
\]
After enlarging the threshold on \(T\), \(0\in S\); finiteness
almost surely follows from \eqref{eq:moments}. Write
\(\mathcal E=C_N H_T^* R^{-N}T^{d-1}\). We show
\begin{align}
 S_t(w)&\le
      \E\bigl[V_S(R+w+e)-V_S(R-w-e)\bigr]+\mathcal E, \label{eq:volume1}\\
 \E\bigl[V_S(R+w+e)-V_S(R-3w+3e)\bigr]
          &\le S_{t-w+2e}(2w)+\mathcal E.                        \label{eq:volume2}
\end{align}
Tile \(\R^d\) by unit cubes centered at lattice sites. Passing from
the center to a point of a cube costs at most \(C\log J\le\delta\)
in \(\mu\)-distance.

Here are the two implications on a successful local test at \(y\).
First, a seed within \(\mu\)-distance \(r_0\le2R\) gives
\(D_y\le t-R+r_0+2\delta\) by the forward and local norm tests.
Second, if \(D_y\le t-R+a\) with \(a=R+O(w)\), there is a seed
within distance \(a+6\delta\). The origin supplies one if it is
that close. Otherwise apply \eqref{eq:cut} with endpoints \(y,0\)
on the boundary of the \(\mu\)-ball about \(y\) of radius
\(a+5\delta\). The local norm test bounds the first cost of each
crossing term from below by \(a+3\delta\). The number of terms is
polynomial in \(R\), hence some second endpoint has \(D\)-value
at most \(t-R\) and lies within distance \(a+6\delta\).
If the origin is a crossing endpoint it is already a seed within
that distance. Both implications use only the box at \(y\), since
\(\mu\ge c\abs{\cdot}\).

If \(D_y\in[t-w,t+w]\) and the tests succeed, the first implication
excludes a seed close enough for the cube to meet the inner parallel
body in \eqref{eq:volume1}. The second puts the entire cube in the
outer body. Failures at such \(y\) are paid for by \eqref{eq:badtests}.
This proves \eqref{eq:volume1}.
For \eqref{eq:volume2}, consider a cube meeting the displayed
volume difference. If its tests succeed, the first implication
gives \(D_y\le t+w+2e\). If \(D_y<t-3w+2e\), the second
implication puts the entire cube in the inner body: its resulting
distance bound \(R-3w+2e+7\delta\) is smaller than
\(R-3w+3e\). This gives \(t-3w+2e\le D_y\le t+w+2e\).
For a cube with failed tests, its center cannot be a seed and
it has a seed within \(2R\). At the first successful larger scale
\(2^{j+1}R\), the forward test with this seed gives
\(\abs{D_y-T}\le C 2^jR\), while the tests at \(2^jR\) failed.
Such a successful scale exists almost surely by the probability
bounds for the tests and summability. Summing \eqref{eq:badtests}
over these scales proves the stated error.

Apply \eqref{eq:volume} with \(B=R+w+e\),
\(l=2w+2e\) and \(L=4w-2e\), then use
\eqref{eq:volume1}--\eqref{eq:volume2}. Dividing by the smaller width gives
\begin{equation}\label{eq:iter}
 \frac{S_t(w)}w\le
 (1+Cw^{-0.02})\frac{S_{t-w+2e}(2w)}{2w}
                   +C_N H_T^*T^{d-1}w^{-N},
\end{equation}
with an arbitrary fixed \(N\) after choosing the earlier exponent
large. We used \(w/R=w^{-0.02}\) and \(e/w=10w^{-0.031}\).
For \(w\ge T^{0.96}\) at center \(T\), the desired relative
bound holds with a uniform constant. It also holds for
\(\abs{t-T}\le2w\) and \(T^{0.96}\le w\le2T^{0.96}\).
For these assertions first discard \(\abs y>C(T+w)\) by
\eqref{eq:moments}, at exponentially small total cost.
On the remaining box, \eqref{eq:homog} places the counted sites
in a \(\mu\)-annulus of radii \(t\pm(w+C(T+w)^{0.95})\)
except for an arbitrarily small inverse-power error. Count lattice
sites by unit cubes, padding radii by \(C\log J\); the volume
is \(O(w(T+w)^{d-1})\). For \(w\) comparable to or larger than
\(T\), the crude ball count suffices. When \(T\) is less than a
fixed power of \(J\), the crude count gives the polynomial factor
allowed in \eqref{eq:shellmain}.

Starting at \(t=T\), iterate \eqref{eq:iter} to width
\(T^{0.96}\), with the last width allowed to exceed this by a
factor of two. The changed centers satisfy
\(\abs{t'-T}\le2w'\) because \(t'=t-w+2e,\ w'=2w\), and
\(2e\le w\) for large \(w_0\).
The product of factors is bounded by
\(\exp(C'w_0^{-0.02})\), and the sum of errors after normalization
by \(T^{d-1}\) is at most \(C'_N w_0^{-N}H_T^*\).
With \(w_0\) a sufficiently large fixed power of \(J\), take the
supremum and absorb this error to obtain a uniform bound on \(H_T^*\)
in the large-\(T\) range. For \(1\le w<w_0\) use monotonicity in
the width. This completes \eqref{eq:shellmain}.

\subsection{Weights and a lower shell count}

Let \(E'\) be a second deterministic energy with \(\abs{E'-E}\le1\);
we still count the shell at \(E\). Let \(\gamma'>0\) be sufficiently
small and put
\[
 Q_i=2+\abs{V_i}+
 \sum_{a\in\{E,E'\}}\left(
   \abs{G_a(i,i)}^{-1}
     +\sum_{j=1}^3\norm{e^{\gamma'\abs{\cdot-i}}G_a^j\delta_i}_2
 \right).
\]
If \(E'=E\) use a single copy. For \(p=y-e_1\) distinct from
\(0,y\), put \(U_y=(D_y-D_p)_+\); for the other sites put \(U_y=0\).
We claim that for \(T,w\ge1\) and \(k\ge0\),
\begin{equation}\label{eq:weight}
 \sum_y\PP\bigl(\abs{D_y-T}\le w,\ \log Q_0+\log Q_y+U_y\ge k\bigr)
       \le C J^C e^{-ck} w(T+w)^{d-1}.
\end{equation}
Use \eqref{eq:triangle}, \eqref{eq:charge} and
\eqref{eq:shellmain} for the case when the forward defect in
\(D_y-D_p\le D(p,y)+\text{defect}\) is at least \(k/4\).
It remains to bound the contribution of
\(D(p,y)\), \(\log Q_0\), or \(\log Q_y\) exceeding \(k/4\).
Each has an exponential tail with polynomial prefactor in \(J\)
from the local and column estimates. We need a bound on their
intersection with the shell.

Approximate the Green entries and columns by those in boxes of
radius \(n\) about the site of interest. At the bounded separation
in \(D(p,y)\), the argument for the finite-box tests gives
logarithmic error \(O(e^{-cn})\) outside events of probability
\(C J^C e^{-c'n}\). For the columns, restrict
\((H-a)G_a^j\delta_i=G_a^{j-1}\delta_i\) to the box for
\(j=1,2,3\) (with \(G_a^0=I\)).
On the event where the full weighted norms and the finite inverse
norm are at most \(e^{\gamma n/20}\), the omitted boundary terms
decay exponentially in \(n\). Iterating the finite inverse at
most three times and using \(\gamma'\le\gamma/4\) shows
exponentially small error in the smaller weighted norm, including
the part outside the box. The complement of the event has the
claimed probability by \eqref{eq:columns} and spectral averaging.
The same accuracy for the logarithm of the diagonal reciprocal
follows after excluding exponentially small diagonals by the
scalar reciprocal tail. Telescoping along doubled box radii
therefore applies also to \(\log Q_i\).

Start at \(n=\lceil k\rceil+n_0\), for a fixed large \(n_0\).
Mark the first finite estimate if it exceeds \(k/8\), and
the later comparisons if a change between consecutive doubled
radii exceeds \(2^{-j}\) at level \(j\ge1\).
For large \(k\), exceeding \(k/4\) requires a mark.
Their probabilities are at most \(C J^C e^{-c 2^j n}\);
they depend on \(O((2^j n)^d)\) sites. Apply
\eqref{eq:charge}, now using \eqref{eq:shellmain} in the
comparison, and sum the marks. The polynomial size of the
conditioning sets is absorbed in the exponential decay.
The weighted estimate for \(1\le w<w_0\) follows by enlarging
to \(w_0\) and paying a power of \(J\).
Bounded \(k\) follows directly from \eqref{eq:shellmain}.
This proves \eqref{eq:weight}.

For energies in a fixed compact set, there are constants
\(\varepsilon,C,K,M_1,c>0\) such that for each fixed \(s\in(0,1)\)
and all sufficiently large \(L\) one has
\begin{equation}\label{eq:crossing}
 \sum_{\substack{\varepsilon L\le y_1\le CL\\
                  0\le y_j\le\varepsilon L,\ j\ge2}}
  \PP\bigl(Q_0,Q_y\le M_1,\ 
            s e^{-K}e^{-L}\le\abs{g_{0y}}\le s e^{-L}\bigr)
                        \ge c L^{d-1}.
\end{equation}
The constants can be selected before \(s\).
To prove this put \(T=L+\log(1/s)\) and consider lattice lines
parallel to \(e_1\) in the displayed box. By
\eqref{eq:moments}, each line has probability at least \(3/4\)
of starting with \(D<T\) and ending with \(D\ge T\)
when \(\varepsilon\) is small and \(C\) large. Apply Markov's
inequality to \(\abs{D}\) at the initial point and the exponential
lower tail to the final point. There are of order \(L^{d-1}\)
lines, with one line in dimension one. Count the first crossing
from below on each. A crossing with overshoot \(D_y-T>K\)
has \(U_y>K\). Summing \eqref{eq:weight} on unit bands of
overshoot, with \(w\) and \(k\) of the order of the overshoot,
makes the expected number of excessively large overshoots at
most \(C e^{-cK} L^{d-1}\), since \(T\le2L\) for large \(L\).
For crossings of overshoot at most \(K\), the expected cost of
discarding those with exceptional \(Q_0\) or \(Q_y\) is at most
\(C_K M_1^{-c} L^{d-1}\). Choose \(K\) and then \(M_1\) so
these costs are smaller than half the expected initial count.
The remaining crossings give \eqref{eq:crossing}.

\section{From shells to conductivity}\label{sec:transport}

\subsection{Upper bound at one frequency scale}

Fix \(F\) and consider pairs crossing \(F\) with \(h/2<e_b-e_a\le h\).
Set \(I=[F-h,F+h]\), \(L=\log(1/h)\). For different eigenvectors
orthogonality gives the identity
\[
 \abs{\ip{\psi_b}{X\psi_a}}^2
   =-\frac12\sum_{x,y}(x_1-y_1)^2
                   \psi_a(x)\psi_a(y)\psi_b(x)\psi_b(y).
\]
Translate \(x\) to zero in the expectation in \eqref{eq:sigma}
and sum the translated original weight \(\abs{\psi_a(-x)}^2\)
over \(x\). The absolute convergence before dropping the sign follows
from \eqref{eq:loc} and \(\sum_b\abs{\psi_b(x)\psi_b(y)}\le1\).
With \([t]_+=\max(t,0)\) this bounds the band mass by
\begin{equation}\label{eq:band}
   C h^3\sum_{y\ne0}\abs y^2\,\E Z_y,\qquad
   Z_y=h^{-2}\sum_{(a,b)\ {\rm in\ the\ band}}
        [-\psi_a(0)\psi_a(y)\psi_b(0)\psi_b(y)]_+ ,
\end{equation}
where band membership includes the crossing restriction and therefore
both energies are in \(I\).
At once \(\E Z_y\le Ch^{-2}e^{-c\abs y}\) by \eqref{eq:loc}, so
the range \(\abs y>C_0L\) contributes a bounded amount to the sum
after choosing \(C_0\) large.

\paragraph{A conditional two-site bound.}
Fix \(y\) and condition outside the pair \(0,y\); write
\(\E_*\) for integration over the pair. Use \(G=G_F\)
and let \(R_*= (H_{\mathrm{ext}}-F)^{-1}\) be the exterior real
inverse. Let \(U\) include the two sites and \(\Gamma\) be hopping
from them to the exterior. The Schur matrix and its first energy
coefficient are
\[
 M_0=(U^*GU)^{-1}
    =\begin{pmatrix}d_1&k\\k&d_2\end{pmatrix}
    =\operatorname{diag}(V_0-F,V_y-F)+A_{\mathrm{pair}}
                              -\Gamma^*R_*\Gamma,
 \qquad W=I+\Gamma^*R_*^2\Gamma .
\]
The diagonal entries \(d_i\) are independent translates of the two
site potentials, given the exterior. For an eigenvector \(\psi_a\)
write \(u_a=U^*\psi_a\), \(w_a=(1-UU^*)\psi_a\) and \(z=e_a-F\).
Testing the exterior rows against \(R_*\Gamma\) and \(R_*^2\Gamma\)
in succession gives
\begin{equation}\label{eq:contact}
    M_0u_a=zWu_a+z^2r_a,\qquad r_a=-(R_*^2\Gamma)^*w_a.
\end{equation}
Indeed \((H_{\mathrm{ext}}-F)w_a=zw_a-\Gamma u_a\).
The columns in these tests exist: \(R_*\Gamma=-(1-UU^*)GU M_0\).
Since \(G^2U\) is defined, this lies in the domain on which the
deleted inverse formula applies, yielding \(R_*^2\Gamma\).
Bessel's inequality gives \(\sum_a\norm{r_a}^2\le2\norm{R_*^2\Gamma}^2\).

For small fixed \(\theta>0\) put
\[
      B_*=2+\norm W+\norm{R_*^2\Gamma}+e^{\theta\abs y}\abs{W_{12}}.
\]
We claim
\begin{equation}\label{eq:twosite}
 \E_* Z_y\le C\min\!\left\{1,\,
    B_*^C\bigl(e^{-\abs{\log(\abs k/h)}}
                     +e^{-\theta\abs y}+h\bigr)\right\}.
\end{equation}
At \(k=0\) the exponential of the negative absolute logarithm is
set to zero.

For the uniform bound, the positive part in \eqref{eq:band} is
at most one quarter of the squared wedge of the two pair columns.
Summing over ordered pairs in \(I\) is at most a constant times
\(\det(U^*P_IU)\) by Cauchy--Binet.
Since \(P_I\le 2h\operatorname{Im}(H-F-ih)^{-1}\), compress the
complex resolvent to the pair, where it is \(A_*^{-1}\) with
\[
     A_*=\begin{pmatrix}u&k'\\ k'&t\end{pmatrix}-iY.
\]
The variables \(u,t\) are independent real translates with bounded
density. The exterior spectral calculus gives
\(hI\le Y\le hB_*I\) and \(\abs{k'-k}\le hB_*\),
using \(\abs{(s-ih)^{-1}-s^{-1}}\le h/s^2\) on the exterior
spectral variable \(s\). Hence
\(\det\operatorname{Im}(A_*^{-1})=\det Y/\abs{\det A_*}^2\).
Integrate this expression in \(u,t\) with respect to Lebesgue
measure, which bounds the integral with respect to the pair
densities up to a constant. Factoring out \(t-iY_{22}\),
the integral in \(u\) is a scalar Lorentzian integral giving
\[
 \frac{\pi\det Y}
 {Y_{11}(t-k'Y_{12}/Y_{11})^2+
          \det Y(Y_{22}+k'^2/Y_{11})}.
\]
The integral in \(t\) is
\(\pi^2\sqrt{\det Y}/\sqrt{Y_{11}Y_{22}+k'^2}\).
It is bounded uniformly and is \(O(B_*h/\abs k)\) if
\(\abs k/h\ge10B_*\). This proves \eqref{eq:twosite} for
\(\abs k/h\ge1\), with the uniform bound used between \(1\) and \(10B_*\).

For \(s_*=\abs k/h<1\) and \(\abs{d_i}\le40hB_*\) at both sites,
subtract the first rows of \eqref{eq:contact} for the pair
\(a,b\) after multiplication by \(\psi_b(0)\) and \(\psi_a(0)\),
respectively. Since \(W_{11}\ge1\) and \(e_b-e_a\ge h/2\),
\[
 \abs{\psi_a(0)\psi_b(0)}
  \le C(s_*+\abs{W_{12}})\norm{u_a}\norm{u_b}
      +Ch(\norm{r_a}\norm{u_b}+\norm{r_b}\norm{u_a}).
\]
Multiply by \(\abs{\psi_a(y)\psi_b(y)}\) and sum, using
Cauchy--Schwarz and the Bessel bounds for the pair rows and \(r_a\).
The small-diagonal box has probability \(O(h^2B_*^2)\), which
cancels the factor \(h^{-2}\) in \(Z_y\).

If \(\abs{d_1}>40hB_*\), solve the first row for \(\psi_a(0)\)
in \eqref{eq:contact} and sum over energies in \(I\) to obtain
\[
 \sum_{e_a\in I}\abs{\psi_a(0)\psi_a(y)}
 \le \frac C{\abs{d_1}}
       \left[h(s_*+\abs{W_{12}})P_I(y,y)
                      +h^2 B_*\sqrt{P_I(y,y)}\right].
\]
Its square times \(h^{-2}\) is an upper bound on \(Z_y\).
Integrate first over \(V_y\), using spectral averaging and
\(P_I(y,y)\le1\), then over the tail of \(d_1\) using the
integral of \(\abs{d_1}^{-2}\), which is \(O((hB_*)^{-1})\).
This yields \(C[(s_*+\abs{W_{12}})^2+h^2B_*^2]/B_*\).
Interchange the sites for the remaining case. As
\(\abs{W_{12}}\le B_* e^{-\theta\abs y}\), this proves
\eqref{eq:twosite} also at small \(s_*\).

\paragraph{Summing the pair estimate.}
Take the endpoint weights \(Q_i\) of Section~\ref{sec:shell}
at the single energy \(F\). Write \(q=Q_0Q_y\), \(r=\abs y\),
and now \(J=2+\abs F\). Choose a small fixed \(\epsilon>0\).
For \(r\) sufficiently large, on \(\log q\le\epsilon r\),
\begin{equation}\label{eq:compare}
 \begin{gathered}
    c/q\le\abs{\det(U^*GU)}\le Cq,\qquad B_*\le Cq^C,\\
    \abs{\log(\abs k/h)-(L-D_y)}\le C\log q.
 \end{gathered}
\end{equation}
Indeed the two diagonal Green entries have moduli between
\(Q_i^{-1}\) and \(Q_i\), while \(\abs{g_{0y}}\le q e^{-\gamma' r}\).
The product of the diagonals dominates the squared off-diagonal
entry. Inversion gives \(k=-g_{0y}/\det(U^*GU)\) and
\(\norm{M_0}\le Cq^2\), giving the logarithmic comparison.
The two columns of \(R_*\Gamma=-(1-UU^*)GU M_0\) have norm
\(O(q^C)\) in weight \(\gamma'/2\) about their respective sites.
For the contribution of the other column, shifting the weight costs
\(e^{\gamma'r/2}\), compensated by the decay of its coefficient \(k\).
Their overlap gives \(e^{\theta r}\abs{W_{12}}\le Cq^C\) for
small \(\theta\). Finally \(R_*^2\Gamma\) involves only the columns
of \(GU,G^2U\) and \(M_0\) by the finite deletion formula.
This proves the bound on \(B_*\).

The quantity \(\E_*Z_y\) is a function of the exterior, so we may
integrate it against the full original law and use \eqref{eq:compare}
as a bound on full samples. On \(\log q>\epsilon r\) use the uniform
conditional bound and the polynomial tails of \(Q_i\), at cost
\(C J^C e^{-cr}\). Bounded \(r\) costs a fixed amount.
For \(r\le C_0L\), choose \(\epsilon\) sufficiently small that powers
of \(q\) in \eqref{eq:twosite} and \eqref{eq:compare} absorb at
most half the exponents in \(e^{-\theta r}\) and \(h\).
We obtain
\[
 \E Z_y \le C J^C(e^{-cr}+e^{-cL})+
 C\E\!\left[e^{-\abs{D_y-L}/2}
             +\mathbf 1_{\{\log q\ge c'\abs{D_y-L}\}}\right]
\]
on this range. Partition \(\abs{D_y-L}\) into unit intervals.
Estimate the exponential term by \eqref{eq:shellmain}, and the
indicator by \eqref{eq:weight} with width \(j+1\) and threshold
\(c'j\) in the \(j\)-th interval. Both summed bounds are
\(C J^C L^{d-1}\). The errors \(e^{-cr}\) and \(e^{-cL}\) sum to
\(O(J^C)\) on \(r\le C_0L\), with the factor \(L^d\) from volume
harmless in the latter case. In \eqref{eq:band} the squared separation
costs \(O(L^2)\). The upper bound for the band is therefore
\(C J^C h^3 L^{d+1}\). Summing the dyadic subbands of \((0,h]\)
gives \eqref{eq:bound} at zero temperature with a polynomial factor
in \(2+\abs F\).

\subsection{A two-energy lower bound}

Take \(E_1,E_2\) in a fixed compact interval, \(h=E_2-E_1>0\)
small, and \(L=\log(1/h)\). Use \eqref{eq:crossing} at \(E_1\),
using \(E'=E_2\) in \(Q_i\). Let \(A_y\) be the event in that
bound and set \(G_j=G_{E_j}\). The count supplies
\(\sum_y\PP(A_y)\ge cL^{d-1}\) over the displayed deterministic box.
On \(A_y\),
\[
        B_i=\ip{G_1\delta_i}{G_2\delta_i}\qquad(i=0,y)
\]
is bounded above and bounded away from zero. Indeed
\[
 \norm{(G_2-G_1)\delta_i}
       \le \tfrac h2(\norm{G_1^2\delta_i}+\norm{G_2^2\delta_i})
\]
by the spectral theorem and the scalar inequality for the product
of two inverse energy distances. Also
\(\norm{G_1\delta_i}\ge\abs{G_1(i,i)}\ge M_1^{-1}\).
Put \(t_j=G_j(0,y)/(h\sqrt{B_0B_y})\). The spectral identity
\((G_2-G_1)(i,l)=h\ip{G_1\delta_i}{G_2\delta_l}\)
and the exponential column bounds imply \(t_2-t_1=o(1)\) uniformly
on \(A_y\), because \(\abs y\ge\varepsilon L\).
Choose \(s>0\) in \eqref{eq:crossing} small after \(M_1,K\)
are fixed, so that for small \(h\) we have
\(0<c_*\le\abs{t_j}\le0.003\), uniformly.

Change the pair potentials by increments with reciprocals
\[
     d_0=-G_1(0,0)+hB_0 x,\qquad d_y=-G_1(y,y)+hB_y z ,
\]
where \(x,z\) are the roots with sum \(-1+t_2^2-t_1^2\) and
product \(t_1^2\), and \(x\) is the root near \(-1\).
The roots exist and satisfy \(-1.01<x<-0.99\), \(\abs z<0.001\)
by the bounds on \(t_j\). The reciprocals and the increments
stay bounded in modulus and bounded away from zero.
Define \(H^*=H+U\operatorname{diag}(1/d_0,1/d_y)U^*\).
Conjugating \(\operatorname{diag}(d_0,d_y)+U^*G_jU\) on both
sides by \(\operatorname{diag}(B_0^{-1/2},B_y^{-1/2})\) and
dividing by \(h\), we obtain respectively
\[
   \begin{pmatrix}x&t_1\\t_1&z\end{pmatrix},
              \qquad
   \begin{pmatrix}x+1&t_2\\t_2&z+1\end{pmatrix}.
\]
The sum and product conditions make both determinants zero.
Their null vectors can be taken as \((\alpha,1)^\top\) and
\((1,\beta)^\top\), where
\(\alpha=-t_1/x\), \(\beta=-t_2/(1+z)\).
Both \(\abs{\alpha}\) and \(\abs{\beta}\) are bounded
away from zero and at most \(0.01\).
After multiplication of the null vectors by
\(\operatorname{diag}(B_0^{-1/2},B_y^{-1/2})\), call them \(w_j\).
The vectors \(G_jUw_j\), normalized to length one, are
eigenvectors \(\psi'_j\) of \(H^*\) at exactly \(E_j\).
This follows from the column equations and the null-vector
identities. Conversely any eigenvector at that energy is a column
combination of this form, since the original \(H\) has no
eigenvector there. Thus the two eigenvalues are simple even
when they are embedded.

The normalization factors are bounded above and away from zero.
Each scaled column has norm \(1+O(h)\), since
\(\norm{G_j\delta_i}^2=B_i+O(h)\), and their cross inner
products decay exponentially in \(r=\abs y\). The dominant columns
and the diagonal reciprocal bounds give
\(\abs{\psi'_2(0)},\abs{\psi'_1(y)}\ge c\).
Before normalization the contribution from two columns at \(y\)
to the dipole is \(\beta(y_1+O(1))\). Indeed its inner product
with \(X-y_1\) is uniformly bounded in modulus by the weighted
column bounds and the unweighted inner product equals \(B_y\).
The origin-origin term is bounded. The mixed terms cost
\(O((1+L)e^{-cr})\) by the exponential weights, with a possibly
smaller \(c\). Hence the absolute dipole is at least \(cL\)
for large \(L\). As changing diagonal potentials leaves \(v\)
unchanged, the simple eigenprojections \(Q'_j\) of \(H^*\)
at \(E_j\) satisfy
\begin{equation}\label{eq:exactres}
                     \abs{(Q'_2 v Q'_1)(0,y)}\ge c h L .
\end{equation}

We explain the limiting step used to give this exact resonance
positive measure. Suppose \(A\) is self-adjoint with a simple
eigenvalue \(E\) and unit eigenvector \(\psi\), and that \(D\)
is self-adjoint with \(\norm D\le 1/2\). For
\(P_\eta=\mathbf 1_{[E-\eta,E+\eta]}(A+\eta D)\)
one has strong convergence to the orthogonal projection onto
\(\C\psi\). For \(\xi\in\operatorname{Dom}(A)\),
\(\norm{P_\eta(A-E)\xi}\le(3\eta/2)\norm\xi\), and the range of
\(A-E\) is dense in \(\psi^\perp\). If \(a=\ip{\psi}{D\psi}\),
choose \(\xi\) in this domain so that
\(\norm{(A-E)\xi+(D-a)\psi}\le r_0\).
Then \(\psi+\eta\xi\) has residual at \(E+\eta a\) of norm at most
\(\eta r_0+\eta^2\norm{(D-a)\xi}\). By spectral calculus the
distance from \(E+\eta a\) to the complement of the interval is
at least \(\eta/2\). This gives
\(\limsup_{\eta\downarrow0}\norm{(1-P_\eta)\psi}\le2r_0\).
Take \(r_0\) to zero. This argument needs no spectral isolation.

For each fixed \(y\) redraw the two potentials independently;
the resulting operator has the original law. On the original
event \(A_y\), restrict the redrawn values to
\(V_i+1/d_i+\eta r_i\), with \(\abs{r_i}\le1/2\).
All these values lie in a common compact interval, so the
redrawing law has density at least \(c\eta^2\) in the two
\(r_i\) coordinates. The operator on this square equals
\(H^*+\eta D\) with \(\norm D\le1/2\).
Let \(I_j(\eta)=[E_j-\eta,E_j+\eta]\). Strong convergence at
each of the two energies, \eqref{eq:exactres}, and Fatou's
lemma give
\begin{equation}\label{eq:redraw}
 \liminf_{\eta\downarrow0}\eta^{-2}
      \E\abs{(P_{I_2(\eta)} v P_{I_1(\eta)})(0,y)}^2
                    \ge c h^2 L^2\PP(A_y).
\end{equation}
The limit is at fixed \(h\). The exterior is unchanged by the
redraw, and the argument uses the original law after averaging
over the original sample, including the original pair potentials.
Sum \eqref{eq:redraw} over the finite deterministic box in
\eqref{eq:crossing}. By \eqref{eq:measure} we obtain
a lower bound \(ch^2 L^{d+1}\) for the lower derivative of \(M\)
on squares centered at \((E_1,E_2)\).
The Lebesgue differentiation theorem gives, on the indicated compact
energy region with \(h=E_2-E_1>0\) sufficiently small,
\[
                  dM(E_1,E_2)\ \ge\
               c h^2(\log(1/h))^{d+1}\,dE_1\,dE_2 .
\]
Use \eqref{eq:kubo}, integrating \(E_1\) over \(F-h<E_1\le F\),
to obtain the measure lower bound of Theorem~\ref{thm:mott}.
Integrating it over \([2h/5,3h/5]\) gives \eqref{eq:lower}
at zero temperature.

\subsection{Positive temperatures}

In the mixture over Fermi energies \(U\), the upper bound from
the band argument grows at most polynomially in \(2+\abs U\).
Its integral against \(-f'_{F,\tau}(U)\) is uniformly bounded
for \(F,\tau\) in the stated compact ranges. For the lower bound,
use only \(U\) in the unit neighborhood of \(F\). The thermal
kernel has uniformly positive mass there for \(0<\tau\le\tau_0\),
and the zero-temperature lower bound is uniform for \(U\)
in the resulting compact energy set. This proves
Theorem~\ref{thm:mott} at positive temperatures.

\section{Full-spectrum localization at strong disorder}\label{sec:strong}

For completeness we give the localization input for the strong-disorder
application. Let \(V_x=\lambda W_x\) with the \(W_x\) independent and
identically distributed with bounded density and
\(\E\abs{W_0}^p<\infty\) for some \(p>0\).
Fix \(0<s<1\). By scaling and integrating on a unit neighborhood
of the pole and its complement,
\[
     \sup_{a\in\R}\E\abs{\lambda W_0-a}^{-s}
                    \le C_s\lambda^{-s}=:b_s.
\]
Take \(\lambda\) so large that \(2d\,b_s<1\). In any finite
subgraph the real inverse at deterministic energy satisfies
\[
                 \E\abs{G(x,y;E)}^s\le C e^{-c\abs{x-y}}
\]
uniformly in \(E\) and the subgraph. To prove this,
condition off \(x\), apply the bound \(b_s\) to the diagonal
reciprocal and for \(x\ne y\) use
\[
    G(x,y;E)=-G(x,x;E)\sum_{u\sim x} G^{(x)}(u,y;E),
\]
where the superscript denotes deletion of \(x\).
Subadditivity of the \(s\)th power of the modulus permits iteration
on the smaller subgraphs. There are at most \((2d)^n\)
self-avoiding paths of length \(n\) and at least \(\abs{x-y}\)
steps are needed. The resulting geometric series is convergent.
All real finite inverses at a deterministic energy exist
almost surely by scalar spectral averaging. This is the usual
large-disorder fractional-moment argument \cite{am}.

In a finite subgraph, scalar spectral averaging at \(x\) implies
that each eigenvalue visible at \(x\) almost surely lies outside
the spectrum of the deletion at \(x\), since that spectrum is
fixed when conditioning outside \(x\). Hence the eigenvalues
are simple: a second eigenvector in a visible eigenspace could
be chosen to vanish at \(x\), and would give an eigenvector of
the deletion. For an eigenvector \(\psi_a\) visible at \(x\),
its exterior equations express the ratio \(\psi_a(y)/\psi_a(x)\)
as \(-\sum_{u\sim x} G^{(x)}(u,y;e_a)\) for \(x\ne y\).
The scalar spectral-averaging inequality, applied to this
function of energy after conditioning off \(x\), therefore gives
\[
 \E\sum_{\abs{e_a}\le R}
   \abs{\psi_a(x)}^{2-s}\abs{\psi_a(y)}^s
            \le C R\,e^{-c\abs{x-y}} .
\]
The same bound with the sites exchanged and the arithmetic--geometric
mean inequality give the estimate with \(\abs{\psi_a(x)\psi_a(y)}\)
in the sum. For \(\abs{e_a}>R\), that sum is bounded by half the
sum of diagonal spectral masses at the two sites. Their expectation
is \(O(R^{-p_0})\), for \(0<p_0\le\min(p,2)\), by the spectral
theorem and
\(\ip{\delta_x}{|H|^{p_0}\delta_x}\le\norm{H\delta_x}^{p_0}\).
Taking \(R=e^{\alpha\abs{x-y}}\) for a small fixed \(\alpha>0\)
gives the full-line exponential bound in finite volume.

Exhaust the lattice by boxes. Decouple the exterior of each box,
leaving its original diagonal, on the common domain of the diagonal
operator. The bounded hopping parts converge strongly to \(A\),
so the resolvent identity yields strong resolvent convergence at
nonreal \(z\). Coordinate spectral measures converge against
continuous functions vanishing at infinity. The total variation of
a measure is lower semicontinuous under this convergence. Fatou's
lemma gives the full-lattice expected exponential bound on
the total variations of the mixed coordinate spectral measures
\(\mu_{xy}\).

For each fixed \(x\) this implies
\(\sum_y\norm{\mu_{xy}}_{\mathrm{TV}}<\infty\) almost surely.
Time-average the unitarity identity
\(\sum_y\abs{\ip{\delta_y}{e^{-itH}\delta_x}}^2=1\).
The summation and long-time limit can be interchanged by the
total-variation bound. For each \(y\) the limiting time average is
\(\sum_E\abs{\mu_{xy}(\{E\})}^2\), by integrating the phase against
the product of spectral measures and using dominated convergence.
Summing in \(y\) gives the total point mass of \(\mu_{xx}\),
by orthogonal projection at each atom. This point mass is one.
Intersecting the resulting full-probability events over \(x\)
proves pure point spectrum. The point spectrum of each deletion
is countable and fixed after conditioning off the deleted site,
so scalar spectral averaging again excludes it for all visible
eigenvalues. Simplicity now follows as in finite volume, and the
bound on \(\norm{\mu_{xy}}_{\mathrm{TV}}\) is exactly
\eqref{eq:loc}. This completes the proof of
Corollary~\ref{cor:applications}.

\end{document}